\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={A positive matrix regulator for JT gravity},pdfauthor={Bodi Shaibat},
 pdfsubject={Mathematical physics. Proposed proof. Preprint, version 1.0},
 pdfkeywords={JT gravity, double scaling, random matrices, topological recursion}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\newcommand{\Ai}{\mathrm{Ai}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cL}{\mathcal L}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\secref}[1]{Section~\ref{#1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{A positive matrix regulator for JT gravity}{opening}
\begin{center}
{\LARGE\bfseries A positive matrix regulator for JT gravity\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small \href{https://orcid.org/0009-0007-8783-7960}{ORCID 0009-0007-8783-7960}\par}
\vspace{4pt}
{\small\itshape Preprint, version 1.0\quad $\cdot$\quad 19 December 2026\par}
\end{center}

\begin{abstract}
Can one sequence of finite Hermitian matrix ensembles reproduce both
the thermal expansion and the late-time spectral statistics of
Jackiw--Teitelboim (JT) gravity? We use the finite planar density of
Saad, Shenker and Stanford and impose a fixed hard wall beyond each edge.
The probability law is positive and permits negative energies down to
a fixed floor. We propose a proof that, at every fixed coupling $h>0$,
the large-matrix limit is a determinantal process with an infinite-rank
orthogonal projection kernel. As $h\to0$ after this limit, the thermal
cumulants reproduce the orientable JT amplitudes through every fixed
genus. We bound the remainders uniformly in the band length and
derive the scaled spectral form factor at times of order $1/h$.
\end{abstract}
\tableofcontents

\section{The regulator and the results}\label{sec:results}
The perturbative matrix description of Jackiw--Teitelboim (JT) gravity
specifies a sequence of connected thermal amplitudes. Does one sequence
of finite, positive probability measures have an actual limit realizing
all these asymptotic coefficients? Which correlations does that choice
produce at times of order the inverse coupling? We study these questions
for a fixed choice of the allowed energy interval.

\subsection{Finite measures}
Fix $0<a<1/4$. Take $L\ge L_0$ with $L_0$ large enough that
$a(1+a/L_0)<1/4$. We may increase $L_0$ below. Define
\begin{equation}\label{eq:d}
 d_L(x)=\frac{\sinh(2\pi\sqrt{x(1-x/L)})}{4\pi^2}
 \quad(0<x<L),\qquad
 m_L=\int_0^L d_L(x)\,dx,\qquad m_L=nh .
\end{equation}
Here $h>0$ and $n$ is a positive integer. At fixed $h$ this determines
a unique $L$ for each sufficiently large $n$. The mass is continuous,
strictly increasing by comparison on the old interval, and unbounded.
At fixed $L$ the small parameter takes the values $m_L/n$.

Write $J_L=[-a,L+a]$, $s(x)=\operatorname{dist}(x,[0,L])$ and
\begin{equation}\label{eq:v}
 \begin{aligned}
  \Phi_L(s)&=\frac{1}{2\pi}\int_0^s\sin(2\pi\sqrt{t(1+t/L)})\,dt,\\
  v_L(x)&=2\int_0^L d_L(t)\log|x-t|\,dt+\Phi_L(s(x)).
 \end{aligned}
\end{equation}
The law on complex Hermitian matrices $H$ of size $n$ is proportional
to $\exp(-\Tr v_L(H)/h)\,dH$ with all eigenvalues in $J_L$.
The eigenvalue density is proportional to
$\prod_{j<k}(E_j-E_k)^2\prod_j \exp(-v_L(E_j)/h)$ on $J_L^n$.
These are finite positive measures after normalization. The adjective
positive refers to the probability law. Both $(-a,0)$ and $(L,L+a)$
are allowed. We call $(0,L)$ the band and the two adjoining intervals
the collars.

\subsection{Statements}
Let $K_{L,h}$ be the orthogonal polynomial kernel for Lebesgue measure,
extended by zero on the rest of $X=[-a,\infty)$. For either the finite
or the limiting process put
$Z(\beta)=\sum_j e^{-\beta E_j}$ for $\Re\beta>0$.
Use multilinear cumulants and put $\Var U=\E|U-\E U|^2$.
In the usual JT notation the coupling is $h=e^{-S_0}$. The size
limit below always precedes the expansion in this coupling.

\begin{theorem}[Size limit]\label{th:size}
For each fixed $h>0$, along \eqref{eq:d} as $n\to\infty$ the kernels
converge locally uniformly on $X^2$, including the diagonal, to a
continuous kernel $K_h$. The operators converge in trace norm on every
compact compression and strongly on $L^2(X)$ to an infinite-rank
orthogonal projection. For every compact $D\subset X$,
\begin{equation}\label{eq:tight}
 \sup_{x\in D}\int_A^\infty |K_{L,h}(x,t)|^2\,dt
 \le C_{D,h} A^{-1/2}
\end{equation}
for $A$ and $L$ sufficiently large. The bounds can be taken locally
uniformly in $0<h<\infty$. The processes converge locally in law to
the simple determinantal process of $K_h$, and all joint thermal moments
converge.
\end{theorem}

\begin{theorem}[Fixed orders]\label{th:exp}
Fix $p\ge1$ and $G\ge0$ integers. For the limiting process,
\begin{equation}\label{eq:exp}
 \kappa_p\big(Z(\beta_1),\ldots,Z(\beta_p)\big)
 =\sum_{g=0}^G h^{2g+p-2} Z_{g,p}(\boldsymbol\beta)
     +O_{p,G}(h^{2G+p}) .
\end{equation}
The error as $h\downarrow0$ is uniform on each compact subset of
$\{\Re\beta_j>0\}_{j=1}^p$. The finite processes have expansions
with coefficients $Z^{(L)}_{g,p}$ and the same error bound independent
of $L\ge L_0$ along \eqref{eq:d}. Each $Z^{(L)}_{g,p}$ converges
locally uniformly to $Z_{g,p}$ as $L\to\infty$. With separate principal
roots,
\begin{equation}\label{eq:dc}
 Z_{0,1}=\frac{e^{\pi^2/\beta}}{4\sqrt\pi\,\beta^{3/2}},
 \qquad Z_{0,2}=\frac{\sqrt{\beta_1}\sqrt{\beta_2}}{2\pi(\beta_1+\beta_2)}.
\end{equation}
For $2g+p>2$ the answer is
\begin{equation}\label{eq:wp}
 Z_{g,p}=\int_{\R_+^p} V_{g,p}(\boldsymbol b)
 \prod_{j=1}^p\frac{b_j e^{-b_j^2/(4\beta_j)}}{2\sqrt{\pi\beta_j}}\,db_j .
\end{equation}
Here $V_{g,p}$ are the Weil--Petersson volumes with labelled boundaries
in the convention $V_{0,3}=1$, $V_{1,1}(b)=(b^2+4\pi^2)/48$.
\end{theorem}

\begin{theorem}[Correlations]\label{th:form}
Set $d(E)=\sinh(2\pi\sqrt E)/(4\pi^2)$ for $E>0$. After the size
limit, the bulk and left edge have the sine and reflected Airy limits
specified in \secref{sec:ramp}. For $\beta>0$ real and $\tau\in\R$ fixed,
\begin{equation}\label{eq:ff}
 \lim_{h\downarrow0}h\,\Var Z(\beta+i\tau/h)
   =\int_0^\infty e^{-2\beta E}\min\{d(E),|\tau|/(2\pi)\}\,dE .
\end{equation}
The same holds for $h\,\E|Z(\beta+i\tau/h)|^2$ when $\tau\ne0$.
At $\tau=0$ the latter diverges.
\end{theorem}

\subsection{Relation to earlier work and proof strategy}
Saad, Shenker and Stanford \cite[Sec.~2.4, (43)--(47)]{SSS}
gave \eqref{eq:d} after translation and a change of interval notation.
Their recursion gives the target amplitudes \eqref{eq:dc}--\eqref{eq:wp}.
In Sec.~5.5, (201) and Fig.~4 they discuss the instability of the
continued potential and contours leaving the real axis at the first
barrier. We end the real interval strictly before that barrier on
both sides. Energy floors, nonperturbative spectra and Fredholm
determinants in JT models have direct precedents in Johnson's work
\cite{J1,J2,JF}. In particular the value near $-0.14649$ in
\cite[Sec.~IV, (25)]{J2} comes from a continuity condition on a
semiclassical string solution. We do not impose that condition here.
Our restriction on $a$ comes from the sign of the exterior force
in \eqref{eq:v}.

The integral in \eqref{eq:ff} is a known prediction
\cite[(2.5)]{SSSY}. For its relation to the sine approximation
see \cite[Sec.~2]{OS}. Our proposed contribution is a convergence
and remainder theorem for the explicit measures
\eqref{eq:d}--\eqref{eq:v}, including the projection and correlation
statements for that same limit.

We use the orthogonal polynomial method of \cite{FIK,DKMVZ}.
As $L$ grows, an error estimate in a single global basis loses a
factor of order $L$. In Sections~\ref{sec:rh}--\ref{sec:bounds} we
keep two bases. This already gives an independent proof for sufficiently
small $h$. In \secref{sec:inverse} we prove invertibility at every
fixed $h$ and identify the coupling that can survive between the edges.
In \secref{sec:kernel} we bound entire projection rows, including their
opposite ends. Sections~\ref{sec:res}--\ref{sec:volumes} combine
uniform estimates with loop equations at fixed $L$. This order
avoids relying on fixed-support asymptotics \cite{BG} as the support
grows. In \secref{sec:ramp} we prove \eqref{eq:ff} separately, since
the compact temperature sets of Theorem~\ref{th:exp} exclude the
relevant growing imaginary parts.

There is no assertion of convergence of the genus series, uniqueness
of the nonperturbative completion, or selection of the walls by a
gravitational path integral. The proof requires neither an infinite
string equation nor a spatial spectral representation.

\section{Exact transformations and the two local solutions}\label{sec:rh}

\subsection{Scalar transform and signs}
Take the principal logarithm in
\[
 g(z)=\int_0^L d_L(t)\log(z-t)\,dt .
\]
The boundary values on the band satisfy
$g_++g_-=v_L$ and $g_+-g_-=2\pi i\int_x^L d_L$.
In the upper half of a thin neighborhood of the band set
\[
 \phi(z)=2\pi i\int_e^z d_L(t)\,dt
\]
with the square root positive on the band. Use $e=0$ on the left,
$e=L$ on the right, and take Schwarz reflection below. The two upper
choices differ by $2\pi i n h$, so $e^{\phi/h}$ is unambiguous.
Half-exponents will always use a specified edge. On the exterior near
each edge, in its own convention, $\phi=\Phi_L(s)$. For example
$d_L(-s+i0)=i\sin(2\pi\sqrt{s(1+s/L)})/(4\pi^2)$, giving the
negative $x$-derivative on the left. The jumps of $2g'+\phi'$ cancel,
and the sum is bounded at the tips by the square-root behavior of
$d_L$. Thus it extends analytically to a neighborhood of $J_L$ and
equals $v_L'$ there by the boundary formulas and continuity. This
also verifies real analyticity of \eqref{eq:v}. Since $\Phi_L'(s)>0$
on $(0,a]$, the effective exterior potential is strictly positive.
The logarithmic equilibrium inequalities for $v_L/m_L$ hold with
probability density $d_L/m_L$.

Rescaling the support to a fixed interval does not remove the
degeneration. In $u=x/L$ the probability density
$L d_L(Lu)/m_L$ concentrates at $1/2$. For any $0<\epsilon<1/2$,
the maximum of $\sqrt{u(1-u)}$ on $|u-1/2|\ge\epsilon$ is strictly
below its minimum on $|u-1/2|\le\epsilon/2$. Comparison in
\eqref{eq:d} gives a bound $C_\epsilon e^{-c_\epsilon\sqrt L}$
for the normalized density on the former set. Its square-root
coefficient at zero, $L^{3/2}/(2\pi m_L)$, tends to zero. Moreover
$(v_L(L/2)-v_L(0))/m_L$ is twice the mean of
$\log|u-1/2|-\log u$ under that law. The first mean tends to
$-\infty$ by concentration and truncation, while the second stays
bounded by the stated exponential bound near zero. Even up to
additive constants the rescaled potentials therefore have no
uniform continuous limit, as required in the setting of
\cite[Hypothesis~1.1]{BG}.

\subsection{Opening the lenses}
Let $w=e^{-v_L/h}$ on $J_L$ and $p_j$ be monic orthogonal polynomials
with squared norms $H_j$ for $w(t)\,dt$. Use
\[
 Y_1=\binom{p_n}{-2\pi i\,p_{n-1}/H_{n-1}},\qquad
 Y=[Y_1,\cC(Y_1w)],\qquad
 \cC f(z)=\frac{1}{2\pi i}\int\frac{f(t)}{t-z}\,dt .
\]
The interval is directed to the right. Jumps act on the right, the
plus side lies to the left of the orientation, and $\cC_+-\cC_-=I$.
Write $e_j$ for columns of the identity and $e_{jk}$ for matrix units.
Put
\[
 \sigma=\operatorname{diag}(1,-1),\quad U(s)=I+s e_{12},\quad
 B(s)=I+s e_{21},\quad J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Orthogonality gives $Y(z)z^{-n\sigma}=I+O(1/z)$ and the jump is $U(w)$.
There are at most logarithms at the hard ends, so $\det Y=1$ by
removability and normalization.

Put $T=Y e^{-g\sigma/h}$. It tends to $I$ at infinity and extends
across $x<-a$ by integrality in \eqref{eq:d}. The collar jump is
$U(e^{-\Phi_L/h})$. The jump on the band is
\begin{equation}\label{eq:jband}
 \begin{pmatrix} e^{i\Theta_L(x)}&1\\0&e^{-i\Theta_L(x)}\end{pmatrix}
 =B(e^{\phi_-/h})J B(e^{\phi_+/h}),\qquad
 \Theta_L(x)=\frac{2\pi}{h}\int_0^x d_L(t)\,dt .
\end{equation}
In the upper lens put $S=T B(-e^{\phi/h})$, in the lower put
$S=T B(e^{\phi/h})$, and outside put $S=T$. Both lips run from
$0$ to $L$, with jump $B(e^{\phi/h})$. The band jump becomes $J$.

Choose a small constant $0<r<a/4$. Use disks of radius $r$ about
$0,L$. From $0$ the lips follow the rays $\arg z=\pm\pi/3$ up
to $\Re z=2r$, then the horizontals $\Im z=\pm2\sqrt3 r$ up to
$\Re z=L-2r$, ending by reflection in the line $\Re z=L/2$.
On the lips outside the disks,
\begin{equation}\label{eq:lip}
 |e^{\phi(z)/h}|\le \exp[-c_r d_L(\Re z)/h].
\end{equation}
In fact on the vertical segment from $x$ to a lip the square root of
$z(1-z/L)$ has real part at least $\sqrt{x(1-x/L)}$ and imaginary
part bounded by $C\sqrt r$. For the latter, divide the imaginary part
of the radicand by twice the real part of the root and use
$|\Im z|\le \sqrt3\min(x,L-x,2r)$. Hence $\Re d_L(z)\ge d_L(x)/2$
after decreasing $r$. Integrate vertically, noting that the height off
the disks is bounded below. In the whole lens the exponential has
modulus at most one. On either half $x(1-x/L)\ge\min(x,L-x)/2$,
so \eqref{eq:lip} beats every polynomial in distance to the nearer
edge. The exterior jumps away from the disks differ exponentially
little from $I$ as $h\downarrow0$.

\subsection{Outer solution and matching}
Set
\begin{equation}\label{eq:outer}
 N=\frac1{\sqrt{2i}}\begin{pmatrix}1&i\\-1&i\end{pmatrix},\quad
 \gamma=\left(\frac{z-L}{z}\right)^{1/4},\qquad
 M=N^{-1}\operatorname{diag}(\gamma^{-1},\gamma)N ,
\end{equation}
taking the root equal to one at infinity. Then $M_+=M_-J$ on the
band. Near $L$ put $f_R=(3\phi/4)^{2/3}$, positive to the right,
and $\zeta=f_R/h^{2/3}$. Since
$\phi=(2/3)(z-L)^{3/2}(1+O(z-L))$, $f_R'(L)=2^{-2/3}$. The analytic
factors here depend analytically on $1/L$ through zero in a fixed
disk. Thus $f_R$ is conformal there with uniform upper and lower
derivative bounds after shrinking $r$.

Let $\omega=e^{2\pi i/3}$ and
$c_j=(\omega^j\Ai(\omega^j\zeta),\omega^{2j}\Ai'(\omega^j\zeta))^t$.
Define $\mathcal A$ by multiplying each of the following matrices by
$2\sqrt\pi/\sqrt{2i}$. In order from the positive ray counterclockwise,
the four sectors are separated by the upper lens curve in the
$\zeta$-plane, the negative ray and the lower lens curve. Use
\[
 [c_0,-c_2],\qquad [-c_1,-c_2],\qquad
 [-c_2,c_1],\qquad[c_0,c_1].
\]
The relation $c_0+c_1+c_2=0$ gives jumps $U(1)$ on the positive
ray directed out, $B(1)$ on the two lens curves directed in, and $J$
on the negative ray directed in. The scalar Airy asymptotics
\cite[9.7.5--6]{DLMF} give, for every fixed $q\ge0$,
\begin{equation}\label{eq:airy}
 \mathcal A(\zeta)=\zeta^{-\sigma/4}N
 \left(I+\sum_{j=1}^q A_j\zeta^{-3j/2}
          +O_q(|\zeta|^{-3(q+1)/2})\right)
 e^{-(2/3)\zeta^{3/2}\sigma}.
\end{equation}
Use principal powers sectorwise and the corresponding one-sided
limits. All rotated scalar arguments used in these columns avoid
the negative ray by a fixed angle. For instance in the upper left
sector the arguments of $\omega\zeta,\omega^2\zeta$ range near
$[-2\pi/3,-\pi/3]$ and $[0,\pi/3]$ respectively, with arbitrarily
small fixed angular enlargement for $r$ small. Their exponentials
have the required column signs. Rotation by $2\pi/3$ reverses the
sign of the inverse three-halves power with the appropriate branches.
Equivalently one can expand the columns separately. The Wronskian
is constant in each sector, and the jumps and leading term give
$\det\mathcal A=1$.

Define the local matrices
\begin{equation}\label{eq:local}
 M_R=M N^{-1}\zeta^{\sigma/4}\mathcal A(\zeta)e^{\phi\sigma/(2h)},
 \qquad M_l(z)=\sigma M_R(L-z)\sigma .
\end{equation}
In the right disk the prefactor of $\mathcal A$ is analytic and
invertible through the tip by cancellation of the fourth roots. On
the band the opposite phases cancel across $J$. Off the band the
diagonal exponentials give exactly the required triangular jumps.
Under $z\mapsto L-z$ the oriented lips and real intervals reverse,
and conjugation by $\sigma$ takes the inverse of each jump back to
the required one. Also $\sigma M(L-z)\sigma=M(z)$. This proves the
matching of jumps at both ends. On the circles, \eqref{eq:airy}
gives an expansion of the matching ratios. The dependence on
$M$ in those ratios needs an estimate in two different bases.

\section{Uniform estimates at both edges}\label{sec:bounds}

Divide $S$ on the right by $M$ outside the disks and by $M_i$
inside disk $i$ to form $R$. The error contour $\Sigma$ consists of
the clockwise circles, the two remaining collar pieces, and the
remaining lips. Write $I+\Delta$ for its jump. On a circle this is
$M_iM^{-1}$. On a lip or collar it is the jump of $S$ conjugated by
$M$. Split at $\Re z=L/2$ and use $i=l,R$ with $b_l=0,b_R=L$.
In each piece use the local coordinate $u=z-b_i$ and set
\begin{equation}\label{eq:frames}
 C_l=N^{-1}\operatorname{diag}(L^{-1/4},L^{1/4})N,\quad C_R=C_l^{-1},
 \quad \mathcal M_i=C_i^{-1}M,\quad
 \delta_{i,L}=C_i^{-1}\Delta C_i .
\end{equation}
In local coordinates let $\Gamma_i$ comprise the corresponding fixed
pieces with horizontal segments extended as rays. Orient as before,
without reflecting the right coordinates. Write $P_{i,L}$ for the
indicator of the actual half, and extend a jump difference or a
density by zero elsewhere. Write $\rho(u)=1+|u|$ and
$X_i=L^2(\Gamma_i,\rho^2|du|)$, with matrix entries and their Euclidean
norm. The direct sum uses the sum norm.

\begin{lemma}[Jump estimates]\label{lem:jump}
For every fixed integer $s\ge0$, in the norm
$\|\rho^s\cdot\|_{L^2\cap L^\infty}$ the jumps $\delta_{i,L}$ are
$O(h)$ for small $h$ and have expansions starting with $h$ with
error $O_{s,q}(h^{q+1})$ after degree $q$, uniformly in $L$.
For $h$ in any compact $H\subset(0,\infty)$ the norms are bounded
and
\begin{equation}\label{eq:jlimit}
 \|\rho^s(\delta_{i,L}-\delta_i)\|_{L^2\cap L^\infty}\le C_{s,H}/L .
\end{equation}
Here $\delta_i$ is obtained by taking the local-coordinate limit of
the jumps. Each expansion coefficient also has a limit.
\end{lemma}

\begin{proof}
On the appropriate half outside the disks, \eqref{eq:outer} gives
$\|\mathcal M_i^{\pm1}\|\le C\rho^{1/4}$ on the contours, using
either trace if needed. In the left frame the first diagonal factor
in the $N$ basis is $(-u/(1-u/L))^{1/4}$. Its limit gives
\begin{equation}\label{eq:minf}
 \mathcal M_\infty(u)
  =N^{-1}\operatorname{diag}((-u)^{1/4},(-u)^{-1/4})N
\end{equation}
with $\arg(-u)=-\pi$ above the positive ray. The right frame follows
by reflection. On the fixed circles the normalized matrices and their
inverses are uniformly bounded. Applying \eqref{eq:airy} to
\eqref{eq:local} in these bases proves the full circle estimate, since
$|\zeta|^{-3/2}=O(h)$ there. Outside the circles the exponential
estimates give $O(h^k)$ for every fixed $k$ in all the indicated
norms. In particular there are no power corrections from either
wall.

For \eqref{eq:jlimit}, on bounded pieces the formulas in the
appropriate edge convention have bounded derivatives in $\lambda=1/L$
down to zero, sector by sector. The lens curves in $u$ are fixed.
For this comparison only, continue the expressions on each half
separately in $\lambda$, using the nearby phase origin. They agree
with the actual jumps for $m_L/h$ integral. No differentiation
of an integer dimension is involved.
On a horizontal ray let $x=|\Re u|\le L/2$. For
$0\le\lambda\le1/L$, differentiation of the phase integral from
the nearby tip, first along the band and then vertically, costs at most
$C(1+x)^C e^{C\sqrt{x}}$. Indeed the root derivative on the real
part is of size $O(t^{3/2})$ since $1-\lambda t\ge1/2$, and the
vertical estimate gives the same polynomial bound there.
The outer factors and their $\lambda$ derivatives cost only powers
of $1+x$. Estimate \eqref{eq:lip}, uniformly for these $\lambda$,
absorbs all these costs, including $h^{-1}$ on $H$. Beyond the
truncation the limiting jump difference decays faster than every
power. Integration of the derivative proves \eqref{eq:jlimit}.
The coefficient assertion uses just the fixed circles.
\end{proof}

\subsection{The exact equation}
Let $D_i=C_i^{-1}(R_-\Delta)C_i$ on the corresponding half.
At finite $L$ the error is normalized at infinity, bounded in each
sector at junctions, and at worst logarithmic at the hard ends.
Shrinking contours therefore gives
\begin{equation}\label{eq:error}
 R_i(z):=C_i^{-1}R(z)C_i
  =I+\sum_j C_i^{-1}C_j\,\cC(P_{j,L}D_j)(z-b_j)\, C_j^{-1}C_i .
\end{equation}
To distinguish the multiplication order define the linear map
$\mathcal T_L$ by
\begin{equation}\label{eq:op}
 (\mathcal T_L D)_i(u)=
 \sum_j C_i^{-1}C_j\,\big[\cC_-(P_{j,L}D_j)\big](b_i+u-b_j)
                     C_j^{-1}C_i\,\delta_{i,L}(u).
\end{equation}
The off-diagonal terms are ordinary Cauchy evaluations except for
trace conventions at the split, irrelevant on sets of length zero.
The output vanishes outside the truncated halves. We have the exact
equation $D=\delta_L+\mathcal T_L D$.

The unweighted $L^2$ Cauchy trace bounds used below are uniform.
For lines extend by zero. On one line use the Fourier half-line
projections, and between parallel lines the additional multiplier
has modulus $e^{-|\xi|d}$ at separation $d$. Use Fourier series
on circles. For incident pieces making a nonzero angle split at the
vertex. The absolute kernel is at most $C/(s+t)$ in the two
arclengths from it, bounded on $L^2$ by Schur's test with weight
$s^{-1/2}$. Combine smooth continuations before restricting. For
separated pieces with one of bounded length the squared kernel is
integrable uniformly by integrating the squared inverse distance
along the other line or bounded arc. The number of pieces is fixed.
In particular the horizontal segments meeting at the artificial
split are restrictions of one line. Treating that split as a
positive separation would give a false bound.

\begin{proposition}[Uniform inversion for small coupling]\label{prop:small}
On $X_l\oplus X_R$ the norm of $\mathcal T_L$ is $O(h)$ uniformly
in $L$. There exists $h_*>0$ independent of $L$ such that for
$0<h\le h_*$ and each $q\ge0$,
\begin{equation}\label{eq:dexp}
 D=\sum_{k=1}^q h^k D^{[k]}_L+O_q(h^{q+1}).
\end{equation}
Each coefficient is bounded uniformly and the same expansion holds
with any additional fixed nonnegative power of $\rho$ on the output.
\end{proposition}

\begin{proof}
For a same-edge term use the unweighted bound with
$\|\rho\delta_{i,L}\|_\infty$. For a cross term the product of the
two conjugating norms is at most $CL$. When $|u|\le L/4$ the other
half is at distance at least $L/4$ even if its input is near the
middle. Use
$\|D_j\|_1\le\|\rho^{-1}\|_2\|D_j\|_{X_j}$ and
$\|\rho\delta_{i,L}\|_2$ on the output. When $|u|> L/4$, absorb $L$
with one additional weight in $\|\rho^2\delta_{i,L}\|_\infty$ and
use the full unweighted bound. In particular, the map from jump
differences to operators is linear and bounded by a constant times
the sum of these weighted norms. This also estimates a jump remainder
after division by its claimed power of $h$.

Take $h_*$ so the norm is at most $1/2$. Write
$\mathcal T_{k,L}$ and $\delta_{k,L}$ for the coefficients of order
$k$. Recursively set
\[
 D^{[k]}_L=\delta_{k,L}
        +\sum_{j=1}^{k-1}\mathcal T_{j,L}D^{[k-j]}_L .
\]
Substitution leaves a residual $O_q(h^{q+1})$. The inverse norm is
at most two. To upgrade the weight, use the residual equation once
more, placing all additional weights on the final jump. This step
does not require a Cauchy projection theorem in the weighted norm.
\end{proof}

\subsection{Limit in operator norm}
Use a tilde for the basis change $\widetilde Q=NQN^{-1}$.
Define constant matrices $A_i$ by the oriented integrals
\begin{equation}\label{eq:shear}
 \widetilde A_l(D_R)=
   \frac{e_{12}}{2\pi i}\int_{\Gamma_R}(\widetilde D_R)_{12}\,dt,
 \qquad
 \widetilde A_R(D_l)=
  -\frac{e_{21}}{2\pi i}\int_{\Gamma_l}(\widetilde D_l)_{21}\,dt .
\end{equation}
These are bounded maps on the weighted spaces. If $j$ denotes the
other edge put
\begin{equation}\label{eq:top}
 (\mathcal T_\infty D)_i=(\cC_-D_i)\delta_i+A_i(D_j)\delta_i .
\end{equation}

\begin{lemma}\label{lem:norm}
For $h$ in a compact $H\subset(0,\infty)$,
$\|\mathcal T_L-\mathcal T_\infty\|\le C_H L^{-1/2}$.
Each coefficient operator in Proposition~\ref{prop:small} converges
in norm to the corresponding coefficient of \eqref{eq:top}.
\end{lemma}

\begin{proof}
For the diagonal blocks use \eqref{eq:jlimit} and
$\|(1-P_{i,L})D_i\|_2\le C L^{-1}\|D_i\|_{X_i}$.
For the cross blocks, outputs with $|u|>L/4$ cost $O_H(L^{-k})$
for any fixed $k$ by the preceding proof with extra weights, also
for the limiting constant maps. For $|u|\le L/4$ the conjugations
in the tilde basis have entry factors $1,L,L^{-1}$. The amplified
entries are $12$ from right to left and $21$ from left to right.
For the actual input range
\[
 \left|\frac{L}{\pm L+t-u}-(\pm1)\right|
    \le \frac{4(|t|+|u|)}{L}.
\]
The other entries cost $O(1/L)$ before integration. On the unit ball,
\[
 \int_{P_{j,L}=1}|t|\,|D_j(t)|\,|dt|\le C\sqrt L,\qquad
 \int_{P_{j,L}=0}|D_j(t)|\,|dt|\le C L^{-1/2}
\]
by Cauchy--Schwarz. Multiply the resulting pointwise error by the
output jump, paying for $|u|$ with a further weight. Use
\eqref{eq:jlimit} for the change of the jump itself. This proves
the norm bound and the signs in \eqref{eq:shear}. For a coefficient
the output is confined to the two fixed circles and the same proof
applies.
\end{proof}

For sufficiently small $h$ the limiting operator is a contraction by
the uniform estimate. Thus both the actual solutions at such fixed $h$
and each $D^{[k]}_L$ separately converge in the weighted space.
This argument suffices for the small-coupling version of all results
below. We next remove the restriction on the coupling in the size
limit.

\section{Invertibility at every fixed positive coupling}\label{sec:inverse}

\subsection{A local estimate for approximate null vectors}
For the left contour $\Gamma=\Gamma_l$ write $\delta=\delta_l$.
All solution matrices in the jump construction are now taken in
left coordinates and in the limit, using \eqref{eq:minf} and the
limit of $C_l^{-1}M_l$. On unweighted $L^2(\Gamma)$ of rows put
\begin{equation}\label{eq:single}
 \cL_h f=f-(\cC_- f)\delta=\cC_+ f-(\cC_- f)(I+\delta).
\end{equation}
We will prove a lower bound and use continuity from small $h$.
In particular, injectivity on its own will not be used to infer
surjectivity.

Before the lens operations the limiting real jump is
\begin{equation}\label{eq:jreal}
 J_T(x)=
 \begin{cases}
 I,& x<-a,\\
 U(e^{-\Phi_\infty(-x)/h}),&-a<x<0,\\
 \begin{pmatrix} e^{i\Theta(x)}&1\\0&e^{-i\Theta(x)}\end{pmatrix},
      &x>0,
 \end{cases}\qquad
 \Theta(x)=\frac{2\pi}{h}\int_0^{\max(x,0)}d(t)\,dt ,
\end{equation}
where $\Phi_\infty$ is \eqref{eq:v} at $1/L=0$.
At any finite point of $\Gamma$ except $-a$ there is a local
sectorwise analytic matrix $F$ with jump $I+\delta$, bounded with
bounded inverse on a sufficiently small disk in the sectors.
Indeed, at a real point use $I$ below and the local analytic
continuation of $J_T$ above. At a nonreal point start with $I$.
Carry out the lens transformations and divide by the respective
normalized local or outer solutions. These operations produce $F$
at circle intersections as well as open pieces and bends. Zero lies
off the error contour. At the open end $-a$ the one-sided limit $Q$
of $\delta$ satisfies $Q^2=0$ since the jump is a conjugate of a
unipotent triangular matrix.

We record two elementary analytic facts used at these junctions.
First, $\cC$ maps contour $L^2$ boundedly into area $L^2$ on compact
sets. For segments extend to lines, apply the parallel-line bound and
integrate transversally. For a circle use its Fourier series on
concentric circles on either side and integrate in the radius.
Second, equal $L^2$ traces glue the sector functions used here
holomorphically across open pieces. This follows by testing the
distributional Cauchy--Riemann equation and taking traces from
parallel lines or concentric circles. The Cauchy integrals have local
$L^2$ convergence of these traces by the same Fourier representations,
and the bounded analytic sector factors extend up to each open piece.
After gluing, any isolated vertex is removable by area square
integrability, which excludes every negative Laurent power.

\begin{lemma}\label{lem:closed}
If $\ker\cL_h=0$, then $\|\cL_h f\|_2\ge c_h\|f\|_2$ with $c_h>0$.
\end{lemma}
\begin{proof}
Otherwise take unit vectors $f_m$ with $g_m=\cL_h f_m\to0$.
After passage to a subsequence $f_m$ converges weakly to zero because
every weak limit is in the kernel. Use a chart $F$ as above and a
smooth cutoff $\chi$ supported in its disk, equal to one in a smaller
disk. In the smaller disk the row
\[
 H_m=(\cC f_m)F^{-1}-\cC(\chi g_m F_+^{-1})
\]
has no jump since $F_+=F_-(I+\delta)$. It is holomorphic there by
the two facts just proved. The area norms are bounded. At every
off-contour point $H_m\to0$ since the Cauchy kernel is in $L^2$ as
a function of the input there. Interior estimates and normal family
compactness imply uniform convergence to zero on a still smaller
closed disk. The traces of the subtracted term go to zero in $L^2$,
so both traces of $\cC f_m$ do as well on that disk. Their difference
is $f_m$.

At $-a$ choose a fixed small cutoff $\chi$ equal to one close to the
endpoint. Its commutator with $\cC_-$ is compact, since the difference
quotient has bounded kernel on compact pieces and square integrable
tails. The operator $B_Q f=(\cC_-f)Q$ satisfies $B_Q^2=0$, so
$I-B_Q$ has inverse $I+B_Q$. Now
\[
 (I-B_Q)(\chi f_m)
   =\chi g_m+\chi(\cC_- f_m)(\delta-Q)
                    +[\chi,\cC_-]f_m\,Q .
\]
In the middle term replace $\chi\cC_- f_m$ by
$\cC_-(\chi f_m)$ modulo a term tending to zero in $L^2$ on the
support. Its norm is thus bounded by
$\sup_{\operatorname{supp}\chi}|\delta-Q|\,
 \|\cC_-\|\,\|\chi f_m\|_2+o(1)$.
Choose the support small enough to absorb this after applying the
inverse. Thus $\chi f_m\to0$.

A finite covering gives convergence on any compact part. On the
remaining tail $f_m=g_m+(\cC_-f_m)\delta$ makes the limsup of the
norm arbitrarily small as the tail recedes. This contradicts the
unit normalization.
\end{proof}

\subsection{The sign in the scalar problem}
\begin{lemma}\label{lem:vanish}
The operator \eqref{eq:single} has trivial kernel for every $h>0$.
\end{lemma}
\begin{proof}
Let $\cL_h f=0$. The identity $f=(\cC_-f)\delta$ places $f$ in
$L^2$ with every polynomial weight. From the homogeneous row
$\cC f$, undo the local or outer division and then the lenses to
obtain a row $T$ with real jump \eqref{eq:jreal}. The gluing just
proved removes the other pieces. At $-a$ the first component extends
across by the jump and area integrability. Subtract from the second
component the first times a local scalar Cauchy integral of the
upper-right jump entry, cut off away from $-a$. The remainder extends
across. Thus there is at most a logarithm. Inside the disk at zero
$\cC f$ is analytic. In the explicit Airy formulas the prefactor is
analytic and the only fractional phase is $O(z^{3/2})$. The row has
bounded values and bounded one-sided derivatives there. In each
half-plane there is a common limiting value at zero from the incident
sectors by the exact lens cancellations.

For $|x|$ large the real traces of $\cC f$ and their derivatives are
$O(1/|x|)$ and $O(1/|x|^2)$. Split the integral at $|t|=|x|/2$ and
use arbitrary weighted decay and fixed distance to the horizontal
lips on the tail. Thus $T_\pm=O(|x|^{-3/4})$ by \eqref{eq:minf}
and the lens bounds. In particular both traces are in $L^2(\R)$.
To justify closing contours, on $s<|z|<2s$ the input with
$|t|\le s/2$ gives $O(1/s)$ in $\cC f$. The remaining Cauchy
integral has squared area norm at most
$Cs\|\ind_{|t|>s/2} f\|_2^2$ by the line bounds. Undoing the lenses
costs a bounded factor by the vertical estimate, and the outer
matrix costs $O(s^{1/4})$. Consequently
\begin{equation}\label{eq:arcs}
 \int_{s<|z|<2s}|T(z)|^2\,dA(z)=O(s^{1/2}) .
\end{equation}
There are radii tending to infinity with combined squared boundary
integral $O(s^{-1/2})$ on the two semicircles.

Integrate $T(z)(-J)T(\bar z)^*$ over an upper semicircle and its
diameter, using these radii. The endpoint indentations vanish.
Cauchy--Schwarz on the arc gives
\[
 \int_{\R}T_-(x)J_T(x)(-J)T_-(x)^*\,dx=0 .
\]
The Hermitian part of $J_T(-J)$ equals $\operatorname{diag}(1,0)$
on the band, $\operatorname{diag}(e^{-\Phi_\infty/h},0)$ on the
collar and zero to its left. This kills the first component on the
band. It vanishes on both sides by the triangular jump, so analytic
gluing and uniqueness give $T_1=0$ everywhere.

Write $u_\pm=T_{2,\pm}$. The remaining equation is
\begin{equation}\label{eq:scalar}
 u_+=e^{-i\Theta}u_- .
\end{equation}
These traces belong to $H^1(\R)$. The logarithmic term disappeared
with $T_1$. At infinity the second column is unchanged by the
triangular lens factors. There the derivative is the second component
of the derivative of $(\cC f)\mathcal M_\infty$, hence
$O(|x|^{-7/4})$. This avoids differentiating an unbounded frequency
to obtain the initial derivative estimate. Differentiating
\eqref{eq:scalar} locally now gives $\Theta' u_-\in L^2(\R)$ globally.

The half-plane Cauchy formulas follow by \eqref{eq:arcs}, with an
additional Cauchy denominator on the closing arcs. Taking $L^2$
traces, the line projections give Fourier supports $[0,\infty)$
and $(-\infty,0]$ for $u_+$ and $u_-$ respectively, with transform
using $e^{-ikx}$. Hence
\begin{equation}\label{eq:freq}
 0\le\int_{\R}\overline u_+(-iu_+')\,dx
   =\int_{\R}\overline u_-(-iu_-')\,dx
       -\int_0^\infty\Theta'(x)|u_-|^2\,dx \le0 .
\end{equation}
Here $\Theta'\ge0$. Each signed first frequency moment vanishes.
An $L^2$ function supported in frequency at a single point is zero.
The Cauchy formulas give $T=0$, and reversing the transformations
and taking the trace difference gives $f=0$.
\end{proof}

The sign is essential. For example $u_\pm(x)=1/(x\pm i)$ have the
indicated half-line supports and solve $u_+=((x-i)/(x+i))u_-$,
whose multiplier has phase derivative $2/(1+x^2)>0$. Positivity
of the rank-one Hermitian part alone would miss this obstruction.

\subsection{Continuity and the coupled inverse}
\begin{proposition}\label{prop:full}
For every $h>0$ the two single-edge operators and $I-\mathcal T_\infty$
are invertible on the indicated weighted spaces. The finite solutions
converge in these spaces, locally uniformly in $h$ along
\eqref{eq:d}, with error $O_H(L^{-1/2})$ on compact coupling intervals.
\end{proposition}

\begin{proof}
On unweighted $L^2$ the left operator is invertible for small $h$
by the jump bound. It is norm continuous at every $h>0$ by
continuity on bounded pieces and uniform tail decay. The set of
invertible couplings is open. At any of its positive limit points,
Lemmas~\ref{lem:closed} and \ref{lem:vanish} give a positive lower
bound on the norm ratio, and hence at least half that bound in a
neighborhood. The inverses along an approaching sequence are
uniformly bounded there. A Neumann perturbation gives invertibility
at the limit point. This proves the assertion on the connected
positive axis. Given weighted data $g$, the unweighted solution
$f=g+(\cC_- f)\delta$ is in $X_l$ with a bounded estimate, since
$\rho\delta$ is bounded.

At the right tip use the same lower-bound proof with the reflected
local matrices. For injectivity reflect the homogeneous analytic row
by $u\mapsto-u$ and multiply on the right by $\sigma$. The horizontal
and real orientations reverse, the circle stays clockwise, and the
reflected local and outer matrices obey \eqref{eq:local} and
\eqref{eq:frames}. In particular on reversing a real jump
$\sigma J_T^{-1}\sigma$ has the left form using the nearby tip as
phase origin. The resulting left row obeys the estimates of
Lemma~\ref{lem:vanish} by the reflected Cauchy integrals. This
argument concerns homogeneous rows and does not identify two
oppositely oriented minus projections. The same continuity and
weight argument applies.

Let $\cL_i$ be the individual weighted operators and
$D_i^0=\cL_i^{-1}\delta_i$ on matrices, row by row. On applying
$\operatorname{diag}(\cL_i^{-1})$ to $I-\mathcal T_\infty$ one
gets $I-\mathcal B$, where
\[
  (\mathcal B D)_i=A_i(D_j)D_i^0 \qquad (j\ne i).
\]
Indeed constant left multiplications commute with the individual
operators. In the tilde basis the left output has zero second row
and the right output has zero first row. The next applications in
\eqref{eq:shear} therefore read zero entries. Thus $\mathcal B^2=0$
and $(I-\mathcal B)^{-1}=I+\mathcal B$. The coupled solution is
\begin{equation}\label{eq:inhom}
 D_i^\infty=(I+A_i(D_j^0))D_i^0 .
\end{equation}
The inverses are bounded on compact $h$ intervals by continuity.
Lemma~\ref{lem:norm} and \eqref{eq:jlimit} now give the stated
convergence by perturbation. The padded equations act by the identity
off the actual halves. Additional fixed weights on the solutions are
bounded by putting them on the output jump in \eqref{eq:op}.
\end{proof}

\subsection{Consequences for analytic evaluation}
On fixed compacta off the error contours at the left end, \eqref{eq:error}
converges, with derivatives, to
\begin{equation}\label{eq:eval}
   (I+A_l(D_R^0))\big(I+\cC D_l^0(z)\big).
\end{equation}
Indeed the same cross estimate gives the constant $A_l(D_R^\infty)
=A_l(D_R^0)$, while the same-edge Cauchy integral uses
\eqref{eq:inhom}. The right formula follows in its own coordinates.
The extra constant is a shear of determinant one by
\eqref{eq:shear}. Hence it drops out of two-column determinants and
of the invariant traces below. The result does not require the
constant itself to vanish.

Here and below analytic evaluations a fixed positive distance from
the error contour have the expansion inherited from \eqref{eq:dexp},
also after any fixed number of derivatives. In particular on fixed
near-tip compacta in the appropriate basis $R_i=I+O(h)$. We also
need expanding rectangles. On boundaries with horizontal sides at
$\pm i\eta$ in imaginary part and vertical sides at $-a-\eta$ and
$L+a+\eta$, take fixed $\eta>2\sqrt3 r+r$. For
\begin{equation}\label{eq:G}
 G_L=C_l^{-1}R M=R_l\mathcal M_l
\end{equation}
the matrix, its inverse, and fixed derivatives are bounded by a
polynomial in $1+|z|$, uniformly in $L$ for small $h$ or $h\in H$
and sufficiently large $L$. After truncation at any fixed degree
$q$, the remainders in the small-$h$ expansion have the same type of
bound times $h^{q+1}$. To verify this for $R_l$ use the distance
to the contour and the $L^1$ bounds in \eqref{eq:error}. For
$|z|\le L/4$ the opposite denominator absorbs $L$. Elsewhere
$L\le4|z|$ is a polynomial cost. For $\mathcal M_l$ use the explicit
fourth roots in \eqref{eq:outer} with \eqref{eq:frames} and
separation from $0,L$. All inverses here have determinant-one
adjugate formulas. The functions and coefficients converge on fixed
portions of the rectangles. In the small-$h$ result these conclusions
also follow directly from Proposition~\ref{prop:small} and
Lemma~\ref{lem:norm}, without the rest of this section.

\section{The kernel and the mass of a row}\label{sec:kernel}

\subsection{Cancellation at the hard ends}
Use $x,t$ for real energies. Set
\begin{equation}\label{eq:CD}
 F_L(x)=(-1)^n C_l^{-1}Y_1(x)e^{-v_L(x)/(2h)},\qquad
 K_{L,h}(x,t)=\frac{\det[F_L(t),F_L(x)]}{2\pi i(x-t)}
 \quad(x,t\in J_L).
\end{equation}
Christoffel--Darboux and $\det C_l=1$ give this identity with the
continuous diagonal. Equivalently the kernel sums the products of
the first $n$ normalized polynomial wave functions
$p_j(x)w(x)^{1/2}/\sqrt{H_j}$, $0\le j<n$, so it is an orthogonal
projection. For clarity, the squared determinant of these functions
at the eigenvalues reproduces the weighted squared Vandermonde up
to a constant. Integrating it by expansion in permutations gives
$n!$ by orthonormality. Integrating out $n-k$ coordinates in the
same way gives the factorial density
$\det[K_{L,h}(x_i,x_j)]_{i,j=1}^k$.
On the band outside the disks, undoing the upper lens gives
\begin{equation}\label{eq:osc}
 F_L(x)=R_l(x)\mathcal M_{l,+}(x)
 \binom{e^{-i\theta_L(x)}}{e^{i\theta_L(x)}},\qquad
 \theta_L=\Theta_L/2 .
\end{equation}
The sign in \eqref{eq:CD} cancels
$\exp(i\pi m_L/h)$. The upper trace of the outer factor extends
analytically through an open interior interval.

In a smaller disk about zero let $f_l(z)=f_R(L-z)$ and put
\[
 B_l(z)=\sigma\mathcal M_R(L-z)N^{-1}f_l(z)^{\sigma/4},
 \qquad \zeta=f_l(x)/h^{2/3}.
\]
The matrix $B_l$ is analytic of determinant $-1$ with uniform local
bounds including derivatives, and $f_l'(0)=-2^{-2/3}$. Formula
\eqref{eq:local} yields
\begin{equation}\label{eq:edge}
 F_L(x)=\frac{2\sqrt\pi}{\sqrt{2i}}\,
    R_l(x) B_l(x) h^{-\sigma/6}\binom{\Ai(\zeta)}{\Ai'(\zeta)} .
\end{equation}
Indeed $C_l^{-1}\sigma=\sigma C_R^{-1}$. For $x>0$ the phase
pair cancels the local exponential and the second $\sigma$ gives
input $(1,-1)^t$ on the lower side at the right tip. The Airy
combination is $-c_2-c_1=c_0$. For $x<0$ the exterior exponential
cancels on the first column, giving the same $c_0$.

On the left collar outside the disk,
\begin{equation}\label{eq:collar}
 F_L(x)=R_l(x)\mathcal M_l(x)e_1 e^{-\Phi_L(-x)/(2h)} .
\end{equation}
The first column before the scalar has no jump there. In fact
$D_l(t)\mathcal M_l(t)e_1=0$ there by upper triangularity.
Thus its collar contribution in \eqref{eq:error} after multiplication
by $\mathcal M_l(z)e_1$ is
\[
 \frac{1}{2\pi i}\int_{\rm collar}
 D_l(t)\,\frac{\mathcal M_l(z)-\mathcal M_l(t)}{t-z}\,e_1\,dt .
\]
The divided difference and all fixed derivatives in $z$ are bounded
on smaller neighborhoods away from zero. The other contour pieces
are separated there. This proves bounds and convergence through
$-a$, where estimating the complete matrix by a supremum norm would
fail. The same calculation works at the right end in its own basis.
Equivalently $p_j(L-x)=(-1)^j p_j(x)$ by symmetry.

Use radii $r$ and $r/4$ in two applications of the construction, so
that the smaller interior and exterior regions cover without estimates
on the matching circles themselves. Equations \eqref{eq:osc}--\eqref{eq:collar}
give convergence with first derivatives on every fixed compact
subset of $X$ for fixed $h>0$. The determinant in \eqref{eq:CD}
then gives local uniform convergence including the diagonal. Write
$K_h$ for the limit. It is real symmetric and defines a positive
contraction by testing compactly supported functions. On each compact
interval the positive continuous kernel has trace equal to its diagonal
integral. For instance compress first to step functions on successively
refined partitions and use uniform continuity and monotone convergence
of the positive trace. These traces converge from finite $L$. Thus
there is trace norm convergence on that interval. To see this, first
compress to a fixed finite-dimensional subspace capturing all but
$\epsilon$ of the limit trace. The compressed matrices converge, and
the positive complementary traces are eventually at most $2\epsilon$.
Each off-diagonal block has trace norm bounded by the square root of
the product of the two diagonal traces by factoring the positive
square root. This proves the assertion, also for smaller measurable
compressions.

\subsection{The opposite half}
Local trace norm convergence alone can lose the projection property.
We prove the needed global row estimate. For fixed $h>0$,
\begin{equation}\label{eq:waves}
 \|F_L(x)\|\le C_h
 \begin{cases}
 (1+x)^{1/4}, &0\le x\le L/2,\\
 L^{1/2}(1+L-x)^{-1/4}, &L/2\le x\le L .
 \end{cases}
\end{equation}
The two collar bounds are $C_h$ on the left and $C_h L^{1/2}$ on
the right. All constants are locally uniform in $h$.

Indeed on the band outside fixed tip neighborhoods
$|\cC D_i(x-b_i)|\le C_h/(1+|x-b_i|)$ by splitting at half the
distance to the tip, using higher weighted bounds on the far input
and fixed separation from the lips. This estimate is taken \emph{before}
the change of basis. On the left it controls $R_l$, as the distance
to the right tip is at least $L/2$. On the right write the product as
\[
 C_l^{-1}RM=\mathcal M_l+(\cC D_l)\mathcal M_l
       + C_l^{-1}C_R(\cC D_R)\mathcal M_R ,
\]
with the corresponding translated arguments and upper traces.
For $v=L-x$ outside the tip neighborhoods, \eqref{eq:outer} gives
$\|\mathcal M_l\|\le C L^{1/2}v^{-1/4}$ and
$\|\mathcal M_R\|\le C(1+v)^{1/4}$. The last term costs at most
$C_h L^{1/2}(1+v)^{-3/4}$. There is only one factor
$\|C_l^{-1}C_R\|\le C\sqrt L$ here. Within fixed tip neighborhoods
and on the collars use the local bounds, with that same single
factor to change the right basis. This proves \eqref{eq:waves}.

For $x$ in a fixed compact and $A$ sufficiently large,
\eqref{eq:CD} and \eqref{eq:waves} bound the three nonempty
contributions from $t>A$, up to constants, by
\[
 \int_A^\infty t^{-3/2}\,dt,\qquad
 L^{-1}\int_0^{L/2}(1+v)^{-1/2}\,dv,\qquad L^{-1}.
\]
The second and third occur only for $L\ge A-a$. This proves
\eqref{eq:tight}. It also bounds the limiting tails by Fatou's
lemma. Pass to the limit in
\[
 \int_X K_{L,h}(x,t)K_{L,h}(t,y)\,dt=K_{L,h}(x,y)
\]
using Cauchy--Schwarz on the tails. Thus $K_h^2=K_h$. Weak operator
convergence on the whole space follows by density, and the identity
$\|K_{L,h}u\|^2=\langle u,K_{L,h}u\rangle$ gives strong convergence
to the projection. This proves a statement about complete rows at
fixed arguments. The total unweighted trace grows with $n$.

The local trace class positive contraction gives a simple
determinantal process \cite[Theorem~3]{Soshnikov}. Local convergence
in law follows, for example, by the Fredholm series of each compactly
supported Laplace functional. The positive minors are bounded by the
product of the diagonals, uniformly bounded on each such compact.
For fixed $h$, on the limiting band $E\ge\epsilon>0$ the matrix
multiplying the phase vector in \eqref{eq:osc} and its derivative
are polynomially bounded in $1+E$ by \eqref{eq:eval} and separation
from the lips. Its determinant is one. Differentiating the phase
pair in \eqref{eq:CD} therefore gives
\begin{equation}\label{eq:diag}
 K_h(E,E)=h^{-1}d(E)+O_{\epsilon,h}((1+E)^C).
\end{equation}
The mean count tends to infinity on expanding intervals. The variance
of each count is at most its mean by the determinantal two-point
identity, so the total count is infinite almost surely. In particular
the projection has infinite rank. The assertion about all thermal
moments in Theorem~\ref{th:size} is proved next.

\section{Thermal integration and uniform remainders}\label{sec:res}

\subsection{Insertions at distinct arguments}
For $x_j$ off $J_L$ write $W_p(x_1,\ldots,x_p)$ for the joint
cumulant of the resolvent traces $\sum_i(x_j-E_i)^{-1}$.
Let $P(x)=Y(x)e_{11}Y(x)^{-1}$ and let $\partial_{[z]}$ insert the
infinitesimal factor $1+\epsilon/(z-t)$ in the eigenvalue weight.
Thus $\partial_{[z]}W_p=W_{p+1}(\cdot,z)$ by normalized differentiation.
At every finite size,
\begin{equation}\label{eq:insert}
 \begin{aligned}
 W_1(x)&=(Y^{-1}Y')_{11}(x),\\
 W_2(x,z)&=\frac{\Tr(P(x)P(z))-1}{(x-z)^2},\\
 \partial_{[z]}P(x)&=\frac{[P(z),P(x)]}{z-x}.
 \end{aligned}
\end{equation}
For the first equality the second column of $Y$ gives the integral
with weight $w(t)/(H_{n-1}(x-t))$ and numerator
$p_n'(x)p_{n-1}(t)-p_{n-1}'(x)p_n(t)$. Change derivatives at $x$
to derivatives at $t$, since the divided differences vanish upon
integration by orthogonality. The diagonal Christoffel--Darboux
identity proves the result. Next,
\[
  (\partial_{[z]}Y(x))Y(x)^{-1}=\frac{P(z)-P(x)}{z-x}.
\]
The two sides have the same additive jump, a removable difference
at the endpoints by logarithmic growth, and limit zero at infinity.
The apparent pole at $x=z$ is removable. Differentiating $P$ and
$W_1$ gives the last two formulas of \eqref{eq:insert}, using
$\Tr(PP')=0$ and $\Tr(P^2)=1$. The variation identities are valid
near the given weight because the finite moment determinants are
nonzero there. Iteration at distinct spectral arguments involves
only finitely many traces of products and powers of argument
differences in denominators. No differentiation of a uniform
asymptotic estimate with respect to the potential is needed.

\subsection{Remove the extensive contribution first}
Take $p$ nested positively oriented rectangles as in \eqref{eq:G}
with fixed, distinct $\eta_j$, separated by positive distances.
Integrating $W_p$ against $\prod_j e^{-\beta_j x_j}dx_j/(2\pi i)$
with one factor $1/(2\pi i)$ per variable gives the desired finite
cumulant. Outside the lens and disks $Y=C_l G_L e^{g\sigma/h}$.
Consequently
\begin{equation}\label{eq:disk}
 W_1=\frac{g'}h+(G_L^{-1}G_L')_{11},\qquad
 C_l^{-1}P C_l=G_L e_{11}G_L^{-1}.
\end{equation}
A common constant conjugation drops out of all higher insertions.
The bare $g'$ need not converge. Its exact contribution after
integration is
\[
 \frac1h\int_0^L e^{-\beta x}d_L(x)\,dx
    \longrightarrow \frac1h\int_0^\infty e^{-\beta x}d(x)\,dx
    =\frac{Z_{0,1}}h
\]
by $d_L\le d$ on the band and a Gaussian integral with $x=u^2$.
This term is kept exact at finite $L$.

By \eqref{eq:G}--\eqref{eq:disk}, for $p\ge1$ and every fixed
$q\ge0$, write on these rectangles
\begin{equation}\label{eq:wexp}
 W_p-\ind_{p=1}\frac{g'}h
       =\sum_{k=0}^{q} h^k w_{p,k}+
       O_{p,q}\left(h^{q+1}\prod_j(1+|x_j|)^{C_{p,q}}\right).
\end{equation}
Indeed the separations bound all denominators and products of the
matrix expansions have just this error by finite multiplication.
The coefficient bounds are polynomial as well. For temperatures
in a compact set as in Theorem~\ref{th:exp}, each thermal factor
on the rightward parts is bounded by $C e^{-c\Re x_j}$ with $c>0$.
Thus the integrated error is $O_{p,q}(h^{q+1})$ independent of $L$.
The right vertical sides vanish as $L\to\infty$ in the coefficient
integrals and also for the exact remainder after disk subtraction at
each fixed $h$. On fixed portions use the convergence in
\secref{sec:inverse}. Domination along the horizontal lines proves
the size limit of each coefficient and of the cumulant itself.
This proves uniform remainders without paying for the dimension or
integrating a fixed absolute error over an expanding interval.

\subsection{Identification with actual statistics}
For any real $b>0$ the preceding first-moment calculation bounds
$\E Z(b)$ uniformly as $L\to\infty$ at fixed $h$. The limiting
process inherits this bound by compact exhaustion. For $E>A>0$ use
$e^{-bE}\le e^{-bA/2}e^{-bE/2}$. Thus all thermal sums are absolutely
convergent almost surely, simultaneously for $\Re\beta>0$ by a
countable exhaustion. To pass a joint moment to the limit, expand
the product of sums according to partitions of coinciding indices.
Each term integrates one determinantal factorial density against a
product of thermal weights with positive real parts after grouping.
The determinant is nonnegative and bounded by the product of its
diagonals. The preceding first-moment bound controls each factor
and makes terms with any argument above $A$ uniformly negligible.
On compact sets use kernel convergence. This proves moment convergence
and completes Theorem~\ref{th:size}. It also shows that the expansion
obtained by integration belongs to the claimed process.

\section{Meromorphic reconstruction at fixed support length}\label{sec:loop}

\subsection{What continues to the sphere}
Fix $L$ throughout this section and take $h=m_L/n$.
Let $w_{1,-1}=g'$ and set all lower orders and the negative orders
of $W_{p\ge2}$ to zero. We give the loop argument in some detail,
following the one-cut ideas of \cite{Eynard,BG}, to track the hard ends
and the terms from differentiating sources.

\begin{lemma}\label{lem:poles}
Apart from the disk and leading cylinder, each coefficient
$w_{p,k}\prod_i dx_i$ is meromorphic on the product of two-sheeted
spheres over the $x_i$ branched at $0,L$. It is odd in each
argument under sheet exchange and can have poles only at the branch
points in that argument. The corrected cylinder is
\begin{equation}\label{eq:cyl}
 \left(w_{2,0}(x,x')+\frac1{(x-x')^2}\right)dx\,dx'
        =\mathsf B(z,z')=\frac{dz\,dz'}{(z-z')^2}
\end{equation}
in any sphere coordinate $z$.
\end{lemma}
\begin{proof}
For every positive order the coefficient of $R$ exterior to the
circles is rational in $x$, vanishing at infinity, with poles only
at the tips. In fact the circle jump coefficients are meromorphic
germs at the corresponding tip. Apply \eqref{eq:airy} on arbitrary
compact subannuli in the punctured disk. The sector expressions
agree across the band because the two matrices have the same jump
there. Across the lips and the exterior ray the discrepancies are
exponentially small on such subannuli, so all power coefficients
agree. The explicit powers in \eqref{eq:airy} and \eqref{eq:outer}
give at worst polynomial growth at the tip. Only the circles enter
the additive problem at each positive order. Its jumps are sums of
these germs times lower interior coefficients holomorphic in the
disk. Their exterior Cauchy transforms are sums of principal parts
by the clockwise orientation. This proves the assertion inductively.

In \eqref{eq:disk} continuation of $M$ across the cut multiplies
it on the right by $J$ or $J^{-1}$. Two exchanges give only a
scalar sign. Thus continuation replaces the formal $P$ by $I-P$
and negates the nondisk part of $W_1$, since the logarithmic derivative
has trace zero. Exchanging one sheet in $W_2$ gives $-W_2-1/(x-x')^2$.
In the commutator identity \eqref{eq:insert}, replacing $P(x)$ by
$I-P(x)$ negates its variation in any distinct argument. Repeated
insertions therefore preserve oddness beyond the leading cylinder.
Symmetry of finite cumulants passes to their coefficients by
uniqueness, giving the rule in every variable. At degree zero
$\Tr(P(x)P(x'))$ is
$(\gamma(x)/\gamma(x')+\gamma(x')/\gamma(x))^2/4$ by
\eqref{eq:outer}. This gives \eqref{eq:cyl} in coordinate
$\gamma^2$, hence in any M\"obius coordinate.

The formulas leave only possible additional poles at coincidences
and infinity. At physical coincidences use nested Cauchy circles
around each cluster in the exterior, disjoint as contours. The exact
functions are holomorphic at coincidences. Cauchy's formula with the
uniform expansion on the product contours removes the apparent poles
coefficient by coefficient. Such exterior neighborhoods suffice to
remove a generic diagonal pole by meromorphic continuation. Parity
removes the other sheet coincidences. At physical infinity the
deterministic $n/x$ in $W_1$ is exhausted by $g'/h$. In a connected
function with $p\ge2$ the deterministic term in any variable has
zero cumulant. By Laurent integration on a sufficiently large fixed
circle all remaining coefficients are $O(x^{-2})$ there, hence
regular as differentials. Parity deals with the other infinity.
\end{proof}

\subsection{The hard ends and the coefficient equation}
Write $J'$ for the list of the other $p-1$ arguments. Modulo a
function holomorphic near the band in $x$, the finite loop equation is
\begin{equation}\label{eq:loop}
 \begin{aligned}
 0\equiv{}&W_{p+1}(x,x,J')
  +\sum_{I\sqcup I'=J'}W_{1+|I|}(x,I)W_{1+|I'|}(x,I')
  -h^{-1}v_L'(x)W_p(x,J')\\
 &+\sum_{z\in J'}\partial_z
    \frac{W_{p-1}(x,J'\setminus z)-W_{p-1}(z,J'\setminus z)}{x-z}.
 \end{aligned}
\end{equation}
The splittings are ordered. For the proof insert exponential sources
for the other resolvents. Integrate an eigenvalue derivative with
test field $\chi(t)/(x-t)$, where
$\chi(t)=(t+a)(L+a-t)$. The boundary terms at \emph{both} hard
ends vanish. The difference between this field and $\chi(x)/(x-t)$
is polynomial in $t,x$. The derivative of the pole field and the
Vandermonde derivative give the square of the trace, since
\[
 \frac{(x-t_i)^{-1}-(x-t_j)^{-1}}{t_i-t_j}
       =\frac1{(x-t_i)(x-t_j)} .
\]
Replace $v_L'(t)$ by $v_L'(x)$ in the pole contribution, leaving
a holomorphic divided difference. The source derivative is the
partial-fraction identity
\[
 \frac1{(x-t)(z-t)^2}=\partial_z
      \frac{(x-t)^{-1}-(z-t)^{-1}}{x-z}.
\]
Divide the expectation by the source partition function and
differentiate in its source parameters at zero. This gives
$\chi(x)$ times the displayed right side equal to a function
holomorphic through $J_L$, with the other arguments outside a
sufficiently thin neighborhood.

We justify using this identity at a fixed power of $h$. At this
fixed $L$ take a thin contour enclosing $J_L$ in the analyticity
domain, shrinking the lens and disks if necessary. The exterior
expansions agree for different choices by uniqueness on common
exterior sets. The expansion on the contour, including the coincident
term by nested Cauchy integration, gives the expansion of the
holomorphic difference with $\chi$ still present. Apply the Cauchy
formula to the latter on this contour. Its exterior Cauchy integral
is zero at every finite size and hence at every order. The interior
integrals therefore extend the coefficients through the interval,
as is also seen by taking two nearby contours. Only now divide by
$\chi(x)$ near $[0,L]$, where it is nonzero. Division near the hard
ends was unnecessary. In particular no finite-size asymptotic estimate
inside the oscillatory region was assumed.

\subsection{Grading and the source terms}
Let $A(x)=v_L'(x)-2g'(x)$ on the physical sheet near the band.
It is locally $\phi'$, odd under sheet exchange and has a simple
zero in a square-root coordinate at either end. At $h^{k-1}$ for
$k\ge0$, move the two disk products and the potential term to the
other side of \eqref{eq:loop}. This isolates $A w_{p,k}$. What remains
is $w_{p+1,k-1}$ at coincidence, products with nonnegative orders
summing to $k-1$, and the derivative terms with $w_{p-1,k-1}$,
modulo functions regular in $x$. Multiplication by $dx/A$ makes
a regular term a holomorphic differential at either tip.

For $k=0$ only the cylinder can have a source, from the disk derivative.
Every other coefficient at that order is a holomorphic differential
on a sphere in the first variable and hence zero. Inductively the
only remaining possible orders are $k=2g+p-2>0$, $g\ge0$ integral.
Indeed the coincidence then uses genus $g-1$, the product genera
sum to $g$, and the derivative uses genus $g$. Conversely any
nonzero term with the lower grading forces this grading for the
output. In the absence of a source, Lemma~\ref{lem:poles} again
forces vanishing. Taking $q=2G+p-1$ in \eqref{eq:wexp} gives exactly
the error $O(h^{2G+p})$, including $p=1,G=0$.

For stable indices put
$\omega_{g,p}=w_{p,2g+p-2}\prod_i dx_i$ and put
$\omega_{0,2}=\mathsf B$. Let $\iota$ denote the deck map and
write $x=x(z)$. The polar part in the first variable of a stable
differential is the polar part of
\begin{equation}\label{eq:polar}
 -\frac{1}{A(x)\,dx}
 \left[
 \omega_{g-1,p+1}(z,\iota z,J')+
 \sum{}'\omega_{g_1,1+|I|}(z,I)\,
         \omega_{g_2,1+|I'|}(\iota z,I')
 \right].
\end{equation}
The prime uses the ordered partitions and genera summing to $g$,
excluding disk factors, and a negative genus gives zero. All
differentials are pulled back, including in the second occurrence
of $z$.

To check this formula, an exchanged stable variable contributes a
minus sign. For a cylinder set $C_j=w_{2,0}(x,x_j)$ and
$q_j=(x-x_j)^{-2}$. By \eqref{eq:cyl} the two sheet values of
$\mathsf B$ divided by $dx\,dx_j$ are $C_j+q_j$ and $-C_j$.
In \eqref{eq:loop} the derivative supplies $q_j$ times the lower
coefficient evaluated at $x$, modulo regular terms. Thus the two
orderings with one stable factor yield $(2C_j+q_j)$ times that
factor. With two cylinders they yield
$2C_1C_2+q_1C_2+q_2C_1$. At coincidence
$w_{2,0}(x,x)\,dx^2=-\mathsf B(z,\iota z)$, obtained by taking
the regular limit on the exchanged sheet. These cases account for
every cylinder and every derivative in \eqref{eq:polar}.
For example, in the limiting left coordinates of
\secref{sec:volumes}, with the two other sphere arguments set to
one, $C=1/(4z(1+z)^2)$ and $q=(1-z^2)^{-2}$.
The coefficient of $z^{-1}$ in $2C^2$ is $-1/2$ and that in
$2C^2+2qC$ is zero. The defect could be hidden by averaging in the
next step.

Finally sum the residues of \eqref{eq:polar} at the two branch points
after multiplication by
\begin{equation}\label{eq:primitive}
   \frac12\int_{\iota z}^{z}\mathsf B(z_1,\cdot).
\end{equation}
The result is $\omega_{g,p}(z_1,J')$. Indeed extend the product
using the true differential in place of its polar representative.
The only additional poles of the primitive as a function of $z$
are $z_1,\iota z_1$. By oddness their residues give two equal
negative halves of the desired value. This is Cauchy reconstruction
on a sphere. No free holomorphic differential remains.

\section{The limiting residues and the JT coefficients}\label{sec:volumes}

\subsection{Separation in the coefficient calculation}
Use the sphere coordinates
\[
 z=\sqrt{\frac{-x}{1-x/L}},\qquad v=\frac{L}{z},\qquad
 x=\frac{-z^2}{1-z^2/L}=L+\frac{v^2}{1-v^2/L}.
\]
Choose $z>0$ for $x<0$ on the physical sheet, so $v>0$ to the
right of $L$. The involution negates either coordinate. At the left
tip the exact germ is
\begin{equation}\label{eq:germ}
 A\,dx=\frac{z\sin(2\pi z/(1-z^2/L))}
               {\pi(1-z^2/L)^2}\,dz
       \ \longrightarrow\ 4z\,y(z)\,dz,\qquad
 y(z)=\frac{\sin(2\pi z)}{4\pi}.
\end{equation}
In fact $A=-\sin(2\pi\sqrt{s(1+s/L)})/(2\pi)$ in the left
collar and $s=z^2/(1-z^2/L)$. The right germ has the same form
in $v$ by reflection. In particular the leading quadratic coefficient
is two at both ends. The sphere kernel has its usual form for two
arguments at one end. Between the two ends it is
\begin{equation}\label{eq:bridge}
 \mathsf B(z,v)=-\frac{L\,dz\,dv}{(L-zv)^2}.
\end{equation}

For a fixed stable coefficient, iterate \eqref{eq:polar}--\eqref{eq:primitive}
a finite number of times, since the positive degree drops at each
step down to cylinders. Use nested circles in the two tip coordinates
of small fixed radii, with descendants on smaller circles and initial
external left points outside the largest circle. Distinct radii
separate the same-end denominators. A coincident exchanged pair
has separation $2|z|$ or $2|v|$. The inverses in \eqref{eq:germ} are
bounded on each chosen circle for sufficiently large $L$. A term
involving the right tip has a path from a left external argument to
that tip, hence at least one factor \eqref{eq:bridge} or its local
primitive. This factor is $O(1/L)$ there, and all other factors are
bounded. One may take the short primitives within the inner disk,
or use their rational expressions. Thus only the left recursion
survives. This finite-residue statement does not discard the
constant in \eqref{eq:eval}, which pertains to the analytic matrix
before forming invariant observables.

\subsection{An independent normalization check at finite length}
One can compute the first one-point correction without the loop
equations. Use $s=x-L$ near the right tip. Then
\[
 \phi_R=\tfrac23 s^{3/2}\big[1+
          (3/(10L)-2\pi^2/5)s+O(s^2)\big].
\]
In the basis $N$, the coefficient of $h$ in the right circle jump is
\[
 \frac{2}{\phi_R}
 \begin{pmatrix}0&(5/72)\gamma^{-2}\\
                  -(7/72)\gamma^2&0\end{pmatrix}.
\]
Indeed the first Airy coefficients in powers of
$((2/3)\zeta^{3/2})^{-1}$ are $5/72$ and $-7/72$ before the
alternating signs in the decaying column. Right multiplication by
$N^{-1}$ after removing the leading powers makes that correction
off diagonal. The two principal parts in order are
\[
 a_R(s)=\frac{\sqrt L}{24}
      \left(\frac{5}{s^2}+\frac{1/L+2\pi^2}{s}\right),
 \qquad b_R(s)=-\frac{7}{24\sqrt L\,s}.
\]
The clockwise Cauchy solution has these exterior principal parts
with positive sign. Since $N\sigma N^{-1}$ is minus the exchange
matrix, the exterior coefficient of $R$ in the same basis has
off-diagonal entries
$a_1=a_R(x-L)+b_R(-x)$ and $b_1=b_R(x-L)+a_R(-x)$.
Taking \eqref{eq:disk} at this order gives
\begin{equation}\label{eq:airysplit}
 \begin{aligned}
 w_{1,1}\,dx
   &=-\tfrac12(\gamma^2\,da_1+\gamma^{-2}\,db_1)\\
   &=\frac18\big[(z^{-4}-c_L z^{-2})\,dz+
                 (v^{-4}-c_L v^{-2})\,dv\big],\qquad
       c_L=\frac3L-\frac{2\pi^2}{3}.
 \end{aligned}
\end{equation}
Use $1/x=1/L-1/z^2$ and $1/(x-L)=1/v^2-1/L$ for the second
line. Independently, \eqref{eq:germ} starts with
$2z^2(1+c_Lz^2+O(z^4))\,dz$ at the left and the analogous
expression at the right. Substitution of
$\mathsf B(z,-z)=-dz^2/(4z^2)$ into the residue rule gives
\eqref{eq:airysplit} term by term. This check tests the two tip
contributions before taking $L$ large.

\subsection{Volume convention}
After stripping differentials the limiting residue multiplier in
\eqref{eq:polar}--\eqref{eq:primitive} is
\begin{equation}\label{eq:mult}
 \frac{\pi}{(z_1^2-z^2)\sin(2\pi z)} .
\end{equation}
Indeed the primitive contributes $z\,dz_1/(z_1^2-z^2)$ and
$d(-z)=-dz$ cancels the minus sign. The cylinder seed is
$(z_1-z_2)^{-2}$ in these coordinates. Equations
\eqref{eq:mult} and \eqref{eq:polar} are precisely the Laplace
recursion of Eynard and Orantin \cite[Theorem~2.1, (2-1)--(2-6)]{EO},
equivalently the recursion in \cite[(53)--(56)]{SSS}. We invoke
the former theorem, based on Mirzakhani's volume recursion
\cite{Mirz}, including polynomiality. In our $V_{g,p}$ the factor
$2^{-\delta_{g,1}\delta_{p,1}}$ of \cite[(2-1)]{EO} is already
absorbed. For instance the first stable three-point scalar in
$z$ coordinates is $\prod_i z_i^{-2}$. The one-point genus-one
residue is
\[
 \Res_{z=0}
   \frac{\pi\,dz}{(z_1^2-z^2)\sin(2\pi z)}\frac1{4z^2}
   =\frac1{8z_1^4}+\frac{\pi^2}{12z_1^2},
\]
the transform of $b(b^2+4\pi^2)/48$. This checks the exceptional
factor and sign.

On writing $z_i=\sqrt{-x_i}$, the limiting stable scalar coefficient
in $x$ coordinates is consequently
\begin{equation}\label{eq:transform}
 \int_{\R_+^p}V_{g,p}(\boldsymbol b)
          \prod_i\frac{-e^{-b_i\sqrt{-x_i}}}{2\sqrt{-x_i}}\,b_i\,db_i .
\end{equation}
Each minus sign comes from $dz_i/dx_i$. The physical cylinder after
subtracting the rational term in \eqref{eq:cyl} is
\[
  \frac{1}{4z_1z_2(z_1+z_2)^2}
    =\int_0^\infty
       \frac{-e^{-bz_1}}{2z_1}\frac{-e^{-bz_2}}{2z_2}\,b\,db .
\]
The fixed-argument limits used here apply on every bounded part of
the open thermal contours, by choosing the residue radii small enough.
Their uniform integrable majorants were established in
\secref{sec:res}.

\subsection{Thermal transform}
On the limiting rectangles open to the right one has
$\Re\sqrt{-x}\ge c(1+|x|)^{-1/2}$. Integrating any polynomial in $b$
against $e^{-b\Re\sqrt{-x}}$ costs only a polynomial in $1+|x|$.
This justifies absolute interchange with the thermal contours,
also with the common $b$ of the cylinder. For fixed $b\ge0$ deform
one factor at a time onto the positive axis. The small circle at zero
costs $O(\sqrt{\epsilon})$ at radius $\epsilon$, and vertical closures
at large positive real part vanish by thermal decay. The lower minus
upper jump of $-e^{-b\sqrt{-x}}/(2\sqrt{-x})$ divided by $2\pi i$
is $\cos(b\sqrt{x})/(2\pi\sqrt{x})$. Thus
\[
 \int_0^\infty e^{-\beta x}\frac{\cos(b\sqrt{x})}{2\pi\sqrt{x}}\,dx
       =\frac{e^{-b^2/(4\beta)}}{2\sqrt{\pi\beta}}
       \qquad(\Re\beta>0).
\]
One does the deformation at fixed $b$ to avoid an unjustified
absolute interchange on the cut. The common-$b$ integral gives
\eqref{eq:dc} for the cylinder. Equation \eqref{eq:transform} gives
\eqref{eq:wp}. Together with the extracted disk, the grading and
the uniform integrated error, this proves Theorem~\ref{th:exp}.

\section{Bulk, edge and the scaled form factor}\label{sec:ramp}

\subsection{Local limits}
Take the size limit first. Denote the limiting phase in
\eqref{eq:osc} by $\theta(E)=\pi\int_0^E d(t)\,dt/h$.
For a compact bulk subset choose a disk smaller than its distance
to zero. In the limit the matrix multiplying the phase pair in
\eqref{eq:osc} has determinant one, and it and its derivative are
bounded there uniformly for small $h$. Replacing the matrix at $t$
by its value at $x$ in \eqref{eq:CD} costs $O(|x-t|)$ in the
determinant. The remaining phase determinant is
$2i\sin(\theta(x)-\theta(t))$. Hence
\begin{equation}\label{eq:sine}
 h K_h(E+hu,E+hv)
 \ \longrightarrow\ \frac{\sin(\pi d(E)(u-v))}{\pi(u-v)}
\end{equation}
locally uniformly for $E>0$, $u,v\in\R$, including the diagonal.
By the same calculation \eqref{eq:diag} holds with a polynomial
bound uniform in small $h$ on $E\ge\epsilon$, using the uniform
weighted Cauchy estimates for the limiting left density.

Use the limiting $f_l$ in \eqref{eq:edge} and
$\zeta(x)=f_l(x)/h^{2/3}$. The Airy kernel is
\[
 K_{\rm Ai}(s,t)=
   \frac{\Ai(s)\Ai'(t)-\Ai'(s)\Ai(t)}{s-t}.
\]
For $x,t$ in a fixed small interval about zero, \eqref{eq:edge}
and a single difference of the analytic prefactors give
\begin{equation}\label{eq:airyerror}
 \begin{aligned}
 K_h(x,t)&=\frac{\zeta(t)-\zeta(x)}{x-t}
        K_{\rm Ai}(\zeta(x),\zeta(t))+O(Q_h(x)Q_h(t)),\\
 Q_h(x)&=h^{-1/6}|\Ai(\zeta(x))|+h^{1/6}|\Ai'(\zeta(x))|.
 \end{aligned}
\end{equation}
The sign uses $\det B_l=-1$ and
$(2\sqrt\pi/\sqrt{2i})^2/(2\pi i)=-1$. The prefactor derivatives
before $h^{-\sigma/6}$ are uniformly bounded. Thus, for
$\lambda=2^{-2/3}$,
\[
 \frac{h^{2/3}}{\lambda}
 K_h\left(-\frac{h^{2/3}s}{\lambda},-\frac{h^{2/3}t}{\lambda}\right)
 \ \longrightarrow\ K_{\rm Ai}(s,t)
\]
locally uniformly. Positive-argument Airy decay in
\eqref{eq:airyerror} gives an integrable bound of the form
$C(1+s)^C e^{-c s^{3/2}}$ for the rescaled diagonal on the
forbidden side in the disk. Outside the disk \eqref{eq:collar}
has an exponentially small diagonal contribution, since the
derivative of the common scalar cancels in the determinant.
These bounds also control the outer tail of the reflected edge.

\subsection{A diagonal estimate with an integrable weight}
For $\beta>0$ fixed,
\begin{equation}\label{eq:weight}
 \int_X e^{-\beta E}
 \left|K_h(E,E)-h^{-1}\ind_{E>0}d(E)\right|\,dE
       \le C_\beta(1+|\log h|).
\end{equation}
Here and below extend $d$ by zero for $E\le0$. To prove this, first
use \eqref{eq:diag} away from zero and the preceding bound on the
negative side, where the total expected count is bounded. In the
disk, the diagonal error from $Q_h^2$ on the band is at most
$C(E+h^{2/3})^{-1/2}$ by the oscillatory Airy bounds
\cite[9.7.9--10]{DLMF}. The Airy equation and these asymptotics give
\[
 K_{\rm Ai}(-s,-s)=\Ai'(-s)^2+s\Ai(-s)^2
                 =\sqrt{s}/\pi+O((1+s)^{-1}),\qquad s\ge0 .
\]
The relation $(2/3)(-f_l(E))^{3/2}=\pi\int_0^E d(t)\,dt$ shows
that the main diagonal in \eqref{eq:airyerror} is
$d(E)/h+O((E+h^{2/3})^{-1})$. Integration proves \eqref{eq:weight}.

\subsection{Exhaustion of the local sine mass}
Let $b_h(x)=e^{-(\beta+i\tau/h)x}$. The determinantal variance is
\[
 \int_X |b_h(x)|^2 K_h(x,x)\,dx
 -\int_{X^2}b_h(x)\overline{b_h(t)}|K_h(x,t)|^2\,dx\,dt .
\]
After multiplication by $h$ the first integral converges by
\eqref{eq:weight}. For the second one may first restrict $x$ to a
compact interval $D\subset(0,\infty)$. Indeed by Cauchy--Schwarz and
the projection identity the absolute discarded integral after scaling
is at most
\[
 \left(h\int_{X\setminus D}|b_h|^2K_h(x,x)\,dx\right)^{1/2}
 \left(h\int_X |b_h|^2 K_h(x,x)\,dx\right)^{1/2}.
\]
This is small in the limit on exhausting $(0,\infty)$.

For $x\in D$, first restrict $|t-x|\le Bh$. The change $t=x+hu$
and \eqref{eq:sine} give the truncated integral of
\[
 e^{-2\beta x} e^{i\tau u}
 \left(\frac{\sin(\pi d(x)u)}{\pi u}\right)^2 .
\]
The error from $|t-x|>Bh$ vanishes as $h\downarrow0$ then
$B\to\infty$. Indeed the unweighted row has scaled mass
$hK_h(x,x)\to d(x)$ uniformly on $D$. The sine square has exactly
this integral and its tails are $O(1/B)$ uniformly there.
The thermal factors are bounded on $X$. Fourier transformation
of the sine square, by convolution of two interval indicators,
gives $(d(x)-|\tau|/(2\pi))_+$. Subtraction proves
\eqref{eq:ff} for every fixed $\tau$.

For $\tau\ne0$, \eqref{eq:weight} bounds the discrepancy in the mean
from the oscillatory disk integral by $O_\beta(1+|\log h|)$.
Integration by parts bounds the latter, including $h^{-1}$, by
$\|(e^{-\beta E}d(E))'\|_{L^1(0,\infty)}/|\tau|$.
This is finite because $d(E)=O(\sqrt E)$ at zero with derivative
$O(E^{-1/2})$ and subexponential growth at infinity. Therefore
$h|\E Z(\beta+i\tau/h)|^2\to0$. At $\tau=0$ the disk in
\eqref{eq:exp} instead makes this term asymptotic to
$Z_{0,1}(\beta)^2/h$. This proves Theorem~\ref{th:form} without
continuing a fixed-temperature expansion into the long-time regime.

\head{Scope and provenance.}
The argument concerns the specified two-wall law at fixed $a$.
All power remainders are at fixed order. No uniform claim is made
as $a\to0$, $h\to\infty$, the order grows, or nonzero $\tau$ approaches
zero in the assertion about the full second moment.

Bodi Shaibat directed the research and selected this result for publication.
OpenAI Codex developed the construction and the proposed proof,
drafted the manuscript and carried out the mathematical and numerical
checks. A further Codex review revised the estimates at the two edges
and the argument for invertibility at every positive coupling.
OpenAI ChatGPT checked selected identities in Sections~7 and~8 and
edited the preprint. These checks do not establish the analytic
estimates. Independent specialist verification of the full proof remains
outstanding.

\Needspace{8\baselineskip}

\end{document}